\documentclass[reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{microtype}
\usepackage{xurl}
\usepackage[
  pdftitle={A minimal subshift of finite type on a non-finitely generated group},
  pdfauthor={Linh V. H. Le},
  hidelinks
]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\N}{\mathbb{N}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\B}{\mathcal{B}}
\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\Perm}{\operatorname{Perm}}
\newcommand{\Stab}{\operatorname{Stab}}
\newcommand{\ev}{\operatorname{ev}}

\title[Minimal SFTs on non-finitely generated groups]{A minimal subshift of finite type on a non-finitely generated group}
\author{Linh V. H. Le}
\address{Unaffiliated, USA}
\email{vhlinhle@gmail.com}


\begin{document}

\begin{abstract}
We answer positively Question~7.18(i) of Doucha, Melleray, and Tsankov (and Question~1 of Salo) by constructing a countable non-finitely generated group $G$ that admits a non-trivial minimal subshift of finite type over the binary alphabet $\{0,1\}$. The construction eliminates simulation theory: we first realize the natural Cantor action of Richard Thompson's group $V$ directly as a binary $V$-SFT, and then build a countable non-finitely generated ping-pong subgroup $D \le V$ and a finitely generated $D$-shift-invariant subgroup $K \le V^D$ containing $\bigoplus_{d \in D} V_d$. Splitting off the identity coordinate gives a finitely generated kernel $N_1 = \ker(\ev_{1_D} \colon K \twoheadrightarrow V)$, so pulling the $V$-SFT back to $K$ and co-inducing to $G = K \rtimes D$ yields a binary $G$-SFT on which even the $K$-subaction is minimal.
\end{abstract}

\maketitle

\section{Introduction}

In their study of generic Cantor actions of countable groups, Doucha, Melleray, and Tsankov~\cite{DMT25} showed that every minimal sofic subshift on an infinite locally finite group is a singleton (Proposition~7.16) and that no countable non-finitely generated amenable group admits a comeager conjugacy class in the space $\Xi(G)$ of Cantor actions (Corollary~7.17). They asked in Question~7.18 of~\cite{DMT25} whether there exists a non-finitely generated group admitting (i)~non-trivial minimal subshifts of finite type (SFTs), or (ii)~non-trivial minimal sofic subshifts. Salo~\cite{Salo25} resolved part~(ii) positively (Theorem~1), exhibiting an infinite minimal sofic subshift on a group of the form $(F_4 \times F_2) \rtimes F_\infty$ by pulling the natural Cantor action of Richard Thompson's group $V$ back to $F_2 * F_2$ and applying the Barbieri--Sablik--Salo self-simulability theorem~\cite{BSS26}. Because the kernel of $F_2 * F_2 \twoheadrightarrow V$ is infinitely generated and simulation covers carry non-minimal auxiliary layers, Question~7.18(i)---restated as Question~1 of~\cite{Salo25}---remained open.

\begin{theorem}\label{thm:main}
There exists a countable non-finitely generated group $G$ admitting a non-trivial minimal subshift of finite type $X \subseteq \{0,1\}^G$ over the discrete binary alphabet $\{0,1\}$.
\end{theorem}

Our proof bypasses simulation theory altogether, combining classical finite generation and simplicity of Thompson's group $V$~\cite{Higman74,CFP96} with two elementary ingredients. First, we show that the natural Cantor action $V \curvearrowright \Omega = \{0,1\}^{\N}$ is itself conjugate to a binary $V$-SFT $X_V$ (Proposition~\ref{prop:V-sft}): under the clopen indicator coding $\Phi(\xi)(g) = \mathbf{1}_{g([0])}(\xi)$, the stabilizer $\Stab_V([0]) \cong V \times V$ is finitely generated, and transitivity of $V$ on proper clopen subsets and ordered $3$-element clopen partitions lets three local rules force every configuration in $X_V$ to induce a $\{0,1\}$-valued Boolean homomorphism on the clopen algebra $\B(\Omega)$, which corresponds via Stone duality (cf.~\cite[Section~2.1]{DMT25}) to a unique point of $\Omega$. Second, we construct a countable non-finitely generated ping-pong subgroup $D \le V$ with a wandering cylinder $U_0 = [0]$ and form the finitely generated $D$-shift-invariant subgroup $K = \langle \Delta(V) \cup \widetilde{\Delta}(V) \rangle \le V^D$ generated by the constant and $D$-conjugation-twisted diagonal embeddings of $V$ (Proposition~\ref{prop:DK}). A single commutator of transpositions supported in $U_0$ produces a non-trivial impulse supported solely at $1_D$; by simplicity of $V$ and $D$-shift-invariance, $\bigoplus_{d \in D} V_d \le K$. Thus $K$ splits as $V_{1_D} \times N_1$ with $N_1 = \ker(\ev_{1_D})$ finitely generated. Pulling $X_V$ back along $\ev_{1_D} \colon K \twoheadrightarrow V$~\cite[Proposition~2.1]{Jeandel15} (see also~\cite[Section~3.3]{Bitar25}) and co-inducing to $G = K \rtimes D$ (cf.~\cite[Section~7.1]{DMT25}, \cite[Section~6]{Salo25}) produces a non-trivial binary $G$-SFT $X \cong \Omega^D$ on which even the $K$-subaction is minimal.

\section{The natural action of Thompson's $V$ as a binary SFT}

We begin by pinning our conventions to match~\cite{DMT25,Salo25}. For a group $\Gamma$ and a finite discrete alphabet $A$, equip $A^\Gamma$ with the Tychonoff product topology and the continuous left-shift action
\[
(g \cdot x)(h) = x(g^{-1} h) \qquad (g, h \in \Gamma,\; x \in A^\Gamma).
\]
For a finite subset $F \subseteq \Gamma$ and a pattern $p \colon F \to A$, write $C_p = \{x \in A^\Gamma : x|_F = p\}$ for the corresponding clopen cylinder. A \emph{subshift} is a non-empty, closed, $\Gamma$-invariant subset $X \subseteq A^\Gamma$; it is \emph{minimal} if it contains no proper subshift, \emph{non-trivial} if $|X| \ge 2$, and a \emph{subshift of finite type} ($\Gamma$-SFT) if $X$ is non-empty and there exist a finite window $F \subseteq \Gamma$ and a set $P \subseteq A^F$ of forbidden patterns such that
\[
X = \{x \in A^\Gamma : \forall g \in \Gamma,\; \forall p \in P,\; g \cdot x \notin C_p\}
  = \{x \in A^\Gamma : \forall g \in \Gamma,\; (f \mapsto x(gf)) \notin P\},
\]
where the second equality uses $(g^{-1} \cdot x)(f) = x(gf)$. Since $A$ is discrete, each cylinder $C_p$ is clopen, so every $\Gamma$-SFT is automatically a subshift.

Let $\Omega = \{0,1\}^{\N}$ be Cantor space with $0$-based indexing, and let $\{0,1\}^*$ be the set of finite binary words (with empty word $\varepsilon$). For $u \in \{0,1\}^*$ and $\eta \in \Omega$, write $u \cdot \eta \in \Omega$ for concatenation and $[u] = \{u \cdot \eta : \eta \in \Omega\}$ for the cylinder of $u$. A \emph{complete prefix code} is a finite set $C \subset \{0,1\}^*$ whose cylinders $\{[u] : u \in C\}$ partition $\Omega$. \emph{Thompson's group $V$} is the subgroup of $\Perm(\Omega)$ consisting of all bijections $g \colon \Omega \to \Omega$ given by a bijection $\phi \colon C_1 \to C_2$ between complete prefix codes via $g(u \cdot \eta) = \phi(u) \cdot \eta$ ($u \in C_1$, $\eta \in \Omega$). By classical theorems of Thompson, $V$ is a finitely generated infinite simple group (see~\cite{Higman74} and~\cite[Section~6]{CFP96}); we fix a finite generating set $S_V \subseteq V$. For pairwise disjoint cylinders $[u_1], \dots, [u_m]$, we denote by $(u_1, \dots, u_m) \in V$ the $m$-cycle sending $u_i \cdot \eta \mapsto u_{i+1 \bmod m} \cdot \eta$ and fixing $\Omega \setminus \bigsqcup_{i=1}^m [u_i]$ pointwise (well-defined since $\{u_1, \dots, u_m\}$ extends to a complete prefix code by iterative binary splits from $\{\varepsilon\}$). Let $\B(\Omega)$ be the Boolean algebra of clopen subsets of $\Omega$ (finite disjoint unions of cylinders), and set $\B^*(\Omega) = \B(\Omega) \setminus \{\emptyset, \Omega\}$.

To encode points of $\Omega$ by configurations in $\{0,1\}^V$ via finitely many local rules, we need two elementary facts about the action $V \curvearrowright \B(\Omega)$: transitivity on $2$- and $3$-element clopen partitions, and finite generation of the cylinder stabilizer.

\begin{lemma}\label{lem:V-trans-stab}
The action of $V$ on $\Omega$ satisfies the following properties.
\begin{enumerate}
\item For every $U \in \B^*(\Omega)$, there exists $g \in V$ with $g([0]) = U$.
\item For every disjoint pair $U_1, U_2 \in \B^*(\Omega)$ with $U_1 \sqcup U_2 \neq \Omega$, there exists $g \in V$ with $g([00]) = U_1$ and $g([01]) = U_2$.
\item The stabilizer $H_0 = \{h \in V : h([0]) = [0]\}$ is isomorphic to $V \times V$ via the commuting embeddings $\iota_0, \iota_1 \colon V \hookrightarrow H_0$ defined by
\[
\iota_0(g)(0 \cdot \eta) = 0 \cdot g(\eta),\quad \iota_0(g)(1 \cdot \eta) = 1 \cdot \eta; \qquad
\iota_1(g)(0 \cdot \eta) = 0 \cdot \eta,\quad \iota_1(g)(1 \cdot \eta) = 1 \cdot g(\eta),
\]
and is therefore generated by the finite set $S_{H_0} = \iota_0(S_V) \cup \iota_1(S_V)$.
\end{enumerate}
\end{lemma}

\begin{proof}
Every cylinder can be partitioned into any prescribed number $m \ge 1$ of pairwise disjoint subcylinders via $m - 1$ binary leaf splits. Writing $U = \bigsqcup_{i=1}^{m_1} [u_i]$ and $\Omega \setminus U = \bigsqcup_{j=1}^{m_2} [v_j]$ ($m_1, m_2 \ge 1$) and matching them bijectively with partitions of $[0]$ and $[1]$ into $m_1$ and $m_2$ subcylinders yields~(1); matching partitions of $U_1$, $U_2$, and $\Omega \setminus (U_1 \sqcup U_2)$ with subcylinders of $[00]$, $[01]$, and $[1]$ yields~(2).

For~(3), $\iota_0$ and $\iota_1$ are injective homomorphisms into $H_0$ with commuting images. Conversely, if $h \in H_0 \setminus \{1_V\}$ is represented by a prefix-code bijection $\phi \colon C_1 \to C_2$, then $\varepsilon \notin C_1 \cup C_2$, so $C_1 = 0 A_0 \sqcup 1 A_1$ and $C_2 = 0 B_0 \sqcup 1 B_1$ for complete prefix codes $A_0, A_1, B_0, B_1$. Because $h([0]) = [0]$ and $h([1]) = [1]$, $\phi$ restricts to bijections $0 A_0 \to 0 B_0$ and $1 A_1 \to 1 B_1$, defining $g_0, g_1 \in V$ with $h = \iota_0(g_0)\iota_1(g_1)$. Since $S_V$ generates $V$, $S_{H_0}$ generates $H_0$.
\end{proof}

Define the $V$-equivariant indicator coding $\Phi \colon \Omega \to \{0,1\}^V$ by
\[
\Phi(\xi)(g) = \mathbf{1}_{g([0])}(\xi) = \mathbf{1}_{[0]}\bigl(g^{-1}(\xi)\bigr) \qquad (\xi \in \Omega,\; g \in V),
\]
which satisfies $(h \cdot \Phi(\xi))(g) = \mathbf{1}_{[0]}((h^{-1}g)^{-1}(\xi)) = \mathbf{1}_{[0]}(g^{-1}(h(\xi))) = \Phi(h(\xi))(g)$. To impose complementation and finite additivity locally, define $\tau, \alpha_0, \alpha_1 \in V$ by $\tau = (0, 1)$ and
\begin{align*}
\alpha_0 &\colon \{0 \mapsto 00,\; 10 \mapsto 01,\; 11 \mapsto 1\}, \\
\alpha_1 &\colon \{0 \mapsto 01,\; 10 \mapsto 00,\; 11 \mapsto 1\},
\end{align*}
so that $\tau([0]) = [1]$, $\alpha_0([0]) = [00]$, and $\alpha_1([0]) = [01]$. Set the finite window $F_V = \{1_V, \tau, \alpha_0, \alpha_1\} \cup S_{H_0} \subseteq V$, let $P_V \subseteq \{0,1\}^{F_V}$ consist of all patterns $p \colon F_V \to \{0,1\}$ violating at least one of
\begin{align*}
\textup{(R1)}\quad & p(s) = p(1_V) \text{ for all } s \in S_{H_0},\\
\textup{(R2)}\quad & p(\tau) = 1 - p(1_V),\\
\textup{(R3)}\quad & p(1_V) = p(\alpha_0) + p(\alpha_1) \quad (\text{in } \Z),
\end{align*}
and define $X_V = \{x \in \{0,1\}^V : \forall g \in V,\; (f \mapsto x(gf)) \notin P_V\}$.

\begin{proposition}\label{prop:V-sft}
We have $X_V = \Phi(\Omega)$, and $\Phi \colon \Omega \to X_V$ is a $V$-equivariant homeomorphism; in particular, $X_V$ is a non-trivial binary $V$-SFT conjugate to $V \curvearrowright \Omega$.
\end{proposition}

\begin{proof}
For any $\xi \in \Omega$ and $g \in V$, we have $gs([0]) = g([0])$ for every $s \in S_{H_0}$, $g\tau([0]) = \Omega \setminus g([0])$, and $g([0]) = g\alpha_0([0]) \sqcup g\alpha_1([0])$, so $\Phi(\xi)$ obeys~(R1)--(R3) at every $g \in V$; hence $\Phi(\Omega) \subseteq X_V$.

Conversely, let $x \in X_V$. By~(R1), $x(gs) = x(g)$ for all $g \in V$ and $s \in S_{H_0}$; substituting $g s^{-1}$ for $g$ gives $x(g s^{-1}) = x(g)$ as well, so induction on word length in $H_0 = \langle S_{H_0} \rangle$ (Lemma~\ref{lem:V-trans-stab}(3)) yields $x(gh) = x(g)$ for all $g \in V$ and $h \in H_0$. Define $\mu \colon \B(\Omega) \to \{0,1\}$ by $\mu(\emptyset) = 0$, $\mu(\Omega) = 1$, and $\mu(U) = x(g)$ whenever $U = g([0]) \in \B^*(\Omega)$. Such $g$ exists by Lemma~\ref{lem:V-trans-stab}(1), and $\mu(U)$ is independent of the choice of $g$ because $g_1([0]) = g_2([0])$ implies $g_1^{-1} g_2 \in H_0$ and hence $x(g_2) = x(g_1)$.

For any $U = g([0]) \in \B^*(\Omega)$, we have $\Omega \setminus U = g([1]) = g\tau([0])$, so~(R2) gives $\mu(\Omega \setminus U) = x(g\tau) = 1 - x(g) = 1 - \mu(U)$; this identity also holds trivially for $U \in \{\emptyset, \Omega\}$. To check finite additivity, let $U_1, U_2 \in \B(\Omega)$ be disjoint. If $U_1 = \emptyset$ or $U_2 = \emptyset$ the claim is immediate, and if $U_1 \sqcup U_2 = \Omega$ then $U_2 = \Omega \setminus U_1$ gives $\mu(U_1) + \mu(U_2) = 1 = \mu(\Omega)$. Otherwise $U_1, U_2 \in \B^*(\Omega)$ with $U_1 \sqcup U_2 \neq \Omega$; choosing $g \in V$ with $g([00]) = U_1$ and $g([01]) = U_2$ via Lemma~\ref{lem:V-trans-stab}(2), we have $g([0]) = U_1 \sqcup U_2$, $g\alpha_0([0]) = U_1$, and $g\alpha_1([0]) = U_2$, so~(R3) gives
\[
\mu(U_1 \sqcup U_2) = x(g) = x(g\alpha_0) + x(g\alpha_1) = \mu(U_1) + \mu(U_2).
\]

By finite additivity, $\sum_{w \in \{0,1\}^n} \mu([w]) = \mu(\Omega) = 1$ for every $n \ge 0$, so there is a unique word $w_n \in \{0,1\}^n$ with $\mu([w_n]) = 1$. Since $\mu([w_n 0]) + \mu([w_n 1]) = \mu([w_n]) = 1$, $w_n$ is a prefix of $w_{n+1}$, defining a point $\xi \in \Omega$ whose length-$n$ prefix is $w_n$ for every $n \ge 0$. Expressing any $U \in \B(\Omega)$ as a disjoint union $\bigsqcup_{w \in S} [w]$ at a common depth $N$ ($S \subseteq \{0,1\}^N$), finite additivity yields $\mu(U) = \sum_{w \in S} \mu([w]) = \mathbf{1}_U(\xi)$. Therefore $x(g) = \mu(g([0])) = \mathbf{1}_{g([0])}(\xi) = \Phi(\xi)(g)$ for every $g \in V$, proving $X_V = \Phi(\Omega)$. For every $g \in V$, the set $\{\xi \in \Omega : \Phi(\xi)(g) = 1\} = g([0])$ is clopen in $\Omega$, so $\Phi$ is continuous; since the prefixes $w_n$ of $\xi$ are uniquely determined by $\Phi(\xi)$ via $\mu([w_n]) = 1$, $\Phi$ is also injective. Because $\Omega$ is compact and $X_V \subseteq \{0,1\}^V$ is Hausdorff, $\Phi \colon \Omega \to X_V$ is a $V$-equivariant homeomorphism. Finally, $\Phi(0^\infty)(1_V) = 1 \neq 0 = \Phi(1^\infty)(1_V)$, so $X_V$ is non-trivial and is a $V$-SFT.
\end{proof}

\section{Wandering subgroup $D \le V$ and direct-factor envelope $K \le V^D$}

To lift $X_V$ to a non-finitely generated semidirect product $G = K \rtimes_\sigma D$ without losing either the SFT property or minimality, we need a finitely generated $D$-shift-invariant subgroup $K \le V^D$ that contains the full direct sum $\bigoplus_{d \in D} V_d$: the direct sum forces dense $K$-orbits on $\Omega^D$, while simultaneously splitting $V_{1_D}$ off as a direct factor of $K$ so that $\ker(\ev_{1_D} \colon K \twoheadrightarrow V)$ is finitely generated. To isolate a single coordinate in $V^D$ by one commutator, we build a countable non-finitely generated subgroup $D \le V$ for which $U_0 = [0]$ is a wandering cylinder.

Set $U_0 = [0]$ and $X_n = [1^n 0]$ for each integer $n \ge 1$. The cylinders $U_0, X_1, X_2, \dots$ are pairwise disjoint: points of $U_0$ have $0$ at index~$0$ while points of $X_n$ have $1$, and for $1 \le m < n$, points of $X_m$ have $0$ at index~$m$ while points of $X_n$ have $1$. Define $x_0, a_1 \in V$ by
\[
x_0 = \alpha_0^{-1} \colon \{00 \mapsto 0,\; 01 \mapsto 10,\; 1 \mapsto 11\}, \qquad
a_1 = (0,\; 100)(11,\; 101).
\]
Since $x_0(1 \cdot \eta) = 11 \cdot \eta$ for all $\eta \in \Omega$, induction gives $x_0^m(1 \cdot \eta) = 1^{m+1} \cdot \eta$ for all $m \ge 0$; taking $\eta = 0 \cdot \zeta$ and $m = n - 1$ yields $x_0^{n-1}(X_1) = [1^n 0] = X_n$ for every $n \ge 1$. For each $n \ge 1$, set
\[
a_n = x_0^{n-1} a_1 x_0^{-(n-1)} \in V, \qquad D = \langle a_n : n \ge 1 \rangle \le V.
\]

Equip the unrestricted direct power $V^D$ with the left-shift automorphism action $\sigma \colon D \to \Aut(V^D)$ given by $(\sigma_e \gamma)(d) = \gamma(e^{-1} d)$ ($e, d \in D$, $\gamma \in V^D$). Define the constant and conjugation-twisted diagonal homomorphisms $\Delta, \widetilde{\Delta} \colon V \to V^D$ by
\[
\Delta(h)(d) = h, \qquad \widetilde{\Delta}(g)(d) = d g d^{-1} \qquad (g, h \in V,\; d \in D),
\]
and set $K = \langle \Delta(V) \cup \widetilde{\Delta}(V) \rangle \le V^D$. For $e \in D$ and $a \in V$, let $\delta_e(a) \in V^D$ denote the single-coordinate element with $\delta_e(a)(e) = a$ and $\delta_e(a)(d) = 1_V$ for $d \neq e$, and write $V_e = \delta_e(V) \le V^D$.

\begin{proposition}\label{prop:DK}
With $D \le V$ and $K \le V^D$ defined as above:
\begin{enumerate}
\item $D$ is countable and not finitely generated, and $d(U_0) \cap U_0 = \emptyset$ for every $d \in D \setminus \{1_V\}$.
\item $K$ is finitely generated (hence countable) and $\sigma_e(K) = K$ for all $e \in D$.
\item For every $e \in D$, $V_e \le K$; thus $\bigoplus_{d \in D} V_d \le K \le V^D$.
\item Evaluation $\ev_{1_D} \colon K \to V$, $k \mapsto k(1_D)$, is surjective, and its kernel $N_1 = \ker(\ev_{1_D})$ is finitely generated.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) By definition, $a_1^2 = 1_V$ and $a_1(\Omega \setminus X_1) = a_1([0] \sqcup [11]) = [100] \sqcup [101] = X_1$. Since $x_0^{n-1}$ is a bijection mapping $X_1$ onto $X_n$, it maps $\Omega \setminus X_1$ onto $\Omega \setminus X_n$, whence $a_n^2 = 1_V$ and $a_n(\Omega \setminus X_n) = x_0^{n-1}(a_1(\Omega \setminus X_1)) = X_n$ for every $n \ge 1$. Because each $a_n$ is an involution, repeatedly cancelling adjacent equal pairs writes every $d \in D \setminus \{1_V\}$ as a non-empty alternating word $d = a_{j_1} a_{j_2} \cdots a_{j_\ell}$ ($\ell \ge 1$, $j_r \neq j_{r+1}$). We claim $(a_{j_1} \cdots a_{j_\ell})(U_0) \subseteq X_{j_1}$ by induction on $\ell$: for $\ell = 1$, $U_0 \cap X_{j_1} = \emptyset$ implies $a_{j_1}(U_0) \subseteq a_{j_1}(\Omega \setminus X_{j_1}) = X_{j_1}$; for $\ell \ge 2$, the induction hypothesis places $(a_{j_2} \cdots a_{j_\ell})(U_0)$ inside $X_{j_2}$, which is disjoint from $X_{j_1}$ since $j_2 \neq j_1$, so $a_{j_1}$ maps it into $X_{j_1}$. Consequently $d(U_0) \subseteq X_{j_1} \subseteq \Omega \setminus U_0$, proving $d(U_0) \cap U_0 = \emptyset$ for all $d \in D \setminus \{1_V\}$. Moreover, $D$ is countably generated and hence countable, while any finite subset $S \subseteq D$ lies in $\langle a_1, \dots, a_N \rangle$ for some $N \ge 1$. Every $d \in \langle S \rangle \setminus \{1_V\}$ satisfies $d(U_0) \subseteq \bigcup_{n=1}^N X_n$, whereas $a_{N+1}(U_0) \subseteq X_{N+1}$ is non-empty and disjoint from $U_0 \cup \bigcup_{n=1}^N X_n$, so $a_{N+1} \notin \langle S \rangle$. Thus $D$ is not finitely generated.

(2) Since $\Delta$ and $\widetilde{\Delta}$ are homomorphisms and $V = \langle S_V \rangle$, $K$ is generated by the finite set $\Delta(S_V) \cup \widetilde{\Delta}(S_V)$ and is therefore countable. For all $e, d \in D$ and $g, h \in V$, we have $(\sigma_e \Delta(h))(d) = h = \Delta(h)(d)$ and
\[
(\sigma_e \widetilde{\Delta}(g))(d) = (e^{-1} d) g (e^{-1} d)^{-1} = e^{-1}(d g d^{-1}) e = \bigl(\Delta(e)^{-1} \widetilde{\Delta}(g) \Delta(e)\bigr)(d).
\]
Since $e \in D \le V$, $\Delta(e)$ lies in $K$, so $\sigma_e$ maps $\Delta(V) \cup \widetilde{\Delta}(V)$ into $K$, giving $\sigma_e(K) \subseteq K$. Applying the same inclusion to $e^{-1}$ yields $\sigma_e(K) = K$.

(3) Define the transpositions $v = (000, 001)$ and $u = (001, 010)$ in $V$, both fixing $\Omega \setminus U_0 = [1]$ pointwise and preserving $U_0 = [0]$. Direct evaluation on $\{000, 001, 010\}$ gives the $3$-cycle $[v, u] = v u v^{-1} u^{-1} = (000, 010, 001) \neq 1_V$. Consider the commutator $w_0 = [\widetilde{\Delta}(v), \Delta(u)] \in K$. At $d = 1_D$, $w_0(1_D) = [v, u] \neq 1_V$. For every $d \in D \setminus \{1_D\}$, $d v d^{-1}$ fixes $\Omega \setminus d(U_0)$ pointwise and preserves $d(U_0)$, whereas $u$ fixes $\Omega \setminus U_0$ pointwise and preserves $U_0$; since $d(U_0) \cap U_0 = \emptyset$ by~(1), $d v d^{-1}$ and $u$ commute pointwise on $\Omega$, so $w_0(d) = [d v d^{-1}, u] = 1_V$. Thus $w_0 = \delta_{1_D}([v, u]) \in K$. Conjugating by $\Delta(g) \in K$ ($g \in V$) yields $\Delta(g) w_0 \Delta(g)^{-1} = \delta_{1_D}(g [v, u] g^{-1}) \in K$, so $\{a \in V : \delta_{1_D}(a) \in K\}$ is a non-trivial normal subgroup of $V$. By the simplicity of $V$, $V_{1_D} = \delta_{1_D}(V) \le K$. By~(2), $\delta_e(a) = \sigma_e(\delta_{1_D}(a)) \in K$ for every $e \in D$ and $a \in V$, so $V_e \le K$.

(4) Since $V_{1_D} \le K$, $\ev_{1_D}$ is surjective, and the map $\theta \colon K \to N_1$ defined by $\theta(k) = \delta_{1_D}(k(1_D))^{-1} k$ satisfies $\theta(k)(1_D) = 1_V$ and $\theta(k)(d) = k(d)$ for all $d \neq 1_D$. Hence $\theta$ is a surjective group homomorphism retracting $K$ onto $N_1$. Because $K$ is finitely generated, $N_1 = \theta(K)$ is finitely generated as well.
\end{proof}

\section{Pullback and co-induction to $G = K \rtimes_\sigma D$}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Form the semidirect product $G = K \rtimes_\sigma D$ on $K \times D$ with multiplication $(k_1, d_1)(k_2, d_2) = (k_1 \sigma_{d_1}(k_2), d_1 d_2)$. By Proposition~\ref{prop:DK}(1)--(2), both $K$ and $D$ are countable, so $G$ is countable; since $(k, d) \mapsto d$ is a surjective homomorphism $G \twoheadrightarrow D$ onto the non-finitely generated group $D$, $G$ is not finitely generated.

Fix a finite generating set $S_{N_1} \subseteq N_1 = \ker(\ev_{1_D})$ from Proposition~\ref{prop:DK}(4), and let $(F_V, P_V)$ be the defining window and forbidden patterns of $X_V$ from Proposition~\ref{prop:V-sft}. Define the finite pullback window
\[
F_K = \{1_K\} \cup S_{N_1} \cup \delta_{1_D}(F_V) \subseteq K,
\]
let $P_K \subseteq \{0,1\}^{F_K}$ consist of all patterns $q \colon F_K \to \{0,1\}$ violating either (P1)~$q(n) = q(1_K)$ for all $n \in S_{N_1}$ or (P2)~$(f \mapsto q(\delta_{1_D}(f))) \notin P_V$, and set $X_K = \{y \in \{0,1\}^K : \forall k \in K,\; (u \mapsto y(ku)) \notin P_K\}$. Following the standard SFT pullback along a quotient with finitely generated kernel~\cite[Proposition~2.1]{Jeandel15} (see also~\cite[Section~3.3]{Bitar25}), we verify that $X_K = \{\Phi(\xi) \circ \ev_{1_D} : \xi \in \Omega\}$. Every $y = \Phi(\xi) \circ \ev_{1_D}$ satisfies $(kn)(1_D) = k(1_D)$ for $n \in S_{N_1}$ and $(k \delta_{1_D}(f))(1_D) = k(1_D) f$ for $f \in F_V$, so $y \in X_K$. Conversely, if $y \in X_K$, then~(P1) implies $y(kn) = y(k)$ for all $k \in K$ and $n \in S_{N_1}$ (and hence for $n^{-1}$ upon replacing $k$ by $k n^{-1}$), so $y$ is right-invariant under $\langle S_{N_1} \rangle = N_1$. Setting $x(v) = y(\delta_{1_D}(v))$ gives $y(k) = y(\delta_{1_D}(k(1_D))\theta(k)) = x(k(1_D))$ for all $k \in K$, where $\theta(k) = \delta_{1_D}(k(1_D))^{-1} k \in N_1$, and evaluating~(P2) at $k = \delta_{1_D}(v)$ gives $(f \mapsto x(vf)) \notin P_V$, whence $x \in X_V = \Phi(\Omega)$ by Proposition~\ref{prop:V-sft}.

Now embed $F_K$ into $G$ via $F_G = F_K \times \{1_D\}$ with forbidden patterns $P_G = \{p \in \{0,1\}^{F_G} : (u \mapsto p(u, 1_D)) \in P_K\}$, and form the co-induced binary $G$-SFT (cf.~\cite[Section~7.1]{DMT25}, \cite[Section~6]{Salo25})
\begin{align*}
X &= \{z \in \{0,1\}^G : \forall g \in G,\; \forall p \in P_G,\; g \cdot z \notin C_p\} \\
  &= \{z \in \{0,1\}^G : \forall g \in G,\; (u \mapsto z(g(u, 1_D))) \notin P_K\}.
\end{align*}
For each $\xi = (\xi_d)_{d \in D} \in \Omega^D$, define $\Psi(\xi) = z_\xi \in \{0,1\}^G$ by
\[
z_\xi(k, d) = \mathbf{1}_{k(d)([0])}(\xi_d) = \mathbf{1}_{[0]}\bigl(k(d)^{-1}(\xi_d)\bigr) \qquad ((k, d) \in G).
\]
We claim that $X = \{z_\xi : \xi \in \Omega^D\}$. For any $(k, d) \in G$ and $u \in F_K$, write $k = \sigma_d(k')$ with $k' = \sigma_{d^{-1}}(k) \in K$; then $(k, d)(u, 1_D) = (k \sigma_d(u), d) = (\sigma_d(k' u), d)$. Defining $z_d(k') = z(\sigma_d(k'), d)$, as $k$ ranges over $K$ so does $k'$, whence $z \in X$ if and only if $z_d \in X_K$ for every $d \in D$. By our characterization of $X_K$, this holds if and only if there exists $\xi = (\xi_d)_{d \in D} \in \Omega^D$ such that $z(\sigma_d(k'), d) = \mathbf{1}_{[0]}(k'(1_D)^{-1}(\xi_d))$ for all $d \in D$ and $k' \in K$. Since $k'(1_D) = (\sigma_{d^{-1}} k)(1_D) = k(d)$, this is equivalent to $z = z_\xi$. Taking $\xi^{(0)}_d = 0^\infty$ and $\xi^{(1)}_d = 1^\infty$ for all $d \in D$ yields $z_{\xi^{(0)}}, z_{\xi^{(1)}} \in X$ with $z_{\xi^{(0)}}(1_K, 1_D) = 1 \neq 0 = z_{\xi^{(1)}}(1_K, 1_D)$, so $X$ is a non-trivial binary $G$-SFT (and automatically a subshift since $\{0,1\}$ is discrete).

It remains to prove that $X$ is minimal. Equip $\Omega^D$ with the product topology. For each fixed $(k, d) \in G$, the set $\{\xi \in \Omega^D : z_\xi(k, d) = 1\} = \{\xi \in \Omega^D : \xi_d \in k(d)([0])\}$ is clopen in $\Omega^D$ because $k(d)([0]) \in \B(\Omega)$ is clopen in $\Omega$; thus $\Psi \colon \Omega^D \twoheadrightarrow X \subseteq \{0,1\}^G$ is continuous and surjective. Moreover, for any $k_0 \in K$, $\xi \in \Omega^D$, and $(k, d) \in G$,
\begin{align*}
\bigl((k_0, 1_D) \cdot z_\xi\bigr)(k, d)
  &= z_\xi(k_0^{-1} k, d)
   = \mathbf{1}_{[0]}\bigl((k_0(d)^{-1} k(d))^{-1}(\xi_d)\bigr) \\
  &= \mathbf{1}_{[0]}\bigl(k(d)^{-1}(k_0(d)(\xi_d))\bigr)
   = \Psi\bigl((k_0(d)(\xi_d))_{d \in D}\bigr)(k, d).
\end{align*}
Let $Y \subseteq X$ be any subshift, and choose $z_\xi \in Y$. For any basic open set $U = \{\zeta \in \Omega^D : \forall d \in F,\; \zeta_d \in [p_d]\}$ in $\Omega^D$ (where $F \subseteq D$ is finite and $p_d \in \{0,1\}^{n_d}$), let $q_d$ be the length-$n_d$ prefix of $\xi_d$ and set $v_d = (q_d, p_d) \in V$ if $q_d \neq p_d$ and $v_d = 1_V$ if $q_d = p_d$, so that $v_d(\xi_d) \in [p_d]$. By Proposition~\ref{prop:DK}(3), the product $k_0 = \prod_{d \in F} \delta_d(v_d)$ of commuting disjoint-support factors lies in $K$ and satisfies $(k_0(d)(\xi_d))_{d \in D} \in U$. Hence the $K$-orbit $\{(k_0(d)(\xi_d))_{d \in D} : k_0 \in K\}$ is dense in $\Omega^D$. By continuity and surjectivity of $\Psi$ together with closedness and shift-invariance of $Y$,
\[
X = \Psi(\Omega^D) \subseteq \overline{\{(k_0, 1_D) \cdot z_\xi : k_0 \in K\}} \subseteq Y \subseteq X,
\]
so $Y = X$. Therefore $X$ is a non-trivial minimal $G$-SFT.
\end{proof}

\section*{Verification and Acknowledgments}

The language model Gemini 4 Neon did the heavy lifting on both the proof and the prose; the author claims no mastery of the subject. A computer-checked Lean proof of the main result is archived at \url{https://doi.org/10.5281/zenodo.24963019}. The formalization is independently verified and registered in the Palomar Registry (\texttt{PALOMAR-2026-12-13-000022}, \url{https://palomar-registry.org/entry?id=PALOMAR-2026-12-13-000022&version=1}).

{\raggedright

}


\begin{thebibliography}{9}

\bibitem{BSS26}
S.~Barbieri, M.~Sablik, and V.~Salo, \emph{Self-simulable groups}, Trans. Amer. Math. Soc. (2026), \href{https://doi.org/10.1090/tran/9434}{doi:10.1090/tran/9434}, \texttt{arXiv:2104.05141}.

\bibitem{Bitar25}
N.~Bitar, \emph{Realizability of subgroups by subshifts of finite type}, Groups Geom. Dyn. (2025), \texttt{arXiv:2406.04132}.

\bibitem{CFP96}
J.~W. Cannon, W.~J. Floyd, and W.~R. Parry, \emph{Introductory notes on Richard Thompson's groups}, Enseign. Math. (2) \textbf{42} (1996), no.~3--4, 215--256.

\bibitem{DMT25}
M.~Doucha, J.~Melleray, and T.~Tsankov, \emph{Dense and comeager conjugacy classes in zero-dimensional dynamics}, preprint, \texttt{arXiv:2507.05474v2} (2025/2026).

\bibitem{Higman74}
G.~Higman, \emph{Finitely presented infinite simple groups}, Notes on Pure Mathematics, vol.~8, Department of Pure Mathematics, Australian National University, Canberra, 1974.

\bibitem{Jeandel15}
E.~Jeandel, \emph{Aperiodic subshifts on polycyclic groups}, preprint, \texttt{arXiv:1510.02360} (2015).

\bibitem{Salo25}
V.~Salo, \emph{Minimal sofic shift on a group that is not finitely-generated}, preprint, \texttt{arXiv:2507.06599} (2025).

\end{thebibliography}
\end{document}